\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\R}{\mathbb{R}}
\newcommand{\norm}[1]{\lVert #1\rVert_+}
\newcommand{\sm}{\setminus}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\begin{document}
\title{The norm of a weighted cut function\\ is not monotone in the edge weights}
\hypersetup{pdftitle={The norm of a weighted cut function is not monotone in the edge weights},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 27 December 2026}
\maketitle
\begin{abstract}
The cut function $d_w$ of a graph with nonnegative edge weights $w$ can be written as the sum of an increasing and a decreasing submodular set function. Let $\norm{d_w}$ be the minimum value of the increasing part on the whole vertex set. B\'erczi, Geh\'er, Imolay, Lov\'asz and Schwarcz asked whether $\norm{d_w}$ is monotone in~$w$. We show that it is not. We give weights in $\{0,1,2\}$ on seven vertices with $\norm{d_w} = 19$ such that the norm increases to $77/4$ when an edge of weight~$1$ is deleted. The proof consists of two explicit set functions and one explicit linear combination of submodular inequalities. The result is formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $V$ be a finite set. A function $f\colon 2^V \to \R$ is \emph{submodular} if $f(X\cup Y)+f(X\cap Y) \le f(X)+f(Y)$ for all $X,Y \subseteq V$, and \emph{increasing} (\emph{decreasing}) if $X \subseteq Y$ implies $f(X) \le f(Y)$ ($f(X) \ge f(Y)$). Let $G = (V,E)$ be a graph with edge weights $w\colon E \to \R_{\ge 0}$. The weighted cut function is
\[
d_w(X) = \sum\,\{\,w(uv) : uv \in E,\ |\{u,v\}\cap X| = 1\,\} \qquad (X \subseteq V).
\]
It is submodular, but in general neither increasing nor decreasing. A \emph{monotonic sum-decomposition} of $d_w$ is a representation $d_w = \varphi_1+\varphi_2$, where $\varphi_1$ is increasing and submodular, $\varphi_2$ is decreasing and submodular, and $\varphi_1(\emptyset) = \varphi_2(\emptyset) = 0$. Such decompositions exist, and B\'erczi, Geh\'er, Imolay, Lov\'asz and Schwarcz~\cite{bgils} study the number
\[
\norm{d_w} = \min\{\varphi_1(V) : d_w = \varphi_1+\varphi_2 \text{ is a monotonic sum-decomposition}\}.
\]
Since $\varphi_2 \le 0$, it is at least the maximum $\max_X d_w(X)$ of the cut function. In the first open problem of~\cite[Section~8]{bgils}, called ``monotonicity conjecture'' there, the authors ask whether
\[
w' \le w \quad\Longrightarrow\quad \norm{d_{w'}} \le \norm{d_w}
\]
always holds, and they call the problem natural and seemingly simple. A positive answer would give a lower bound for the norm: if $w'$ is the restriction of $w$ to a triangle-free subgraph, then $\norm{d_{w'}} = w'(E)$ by~\cite[Theorem~7.4]{bgils}. Wang, Wang and Yue~\cite{wwy} proved that monotonicity holds for $K_5$-free graphs, where the norm is the total weight minus the maximum weight of a fractional triangle packing. We show that monotonicity fails in general.

Our example has the vertex set $V = \{a,b,c,d,x,y,z\}$ and depends on a number $t \ge 0$. The weights $w_t$ are
\begin{gather*}
w_t(ab) = t,\qquad w_t(ac) = w_t(bc) = 2,\qquad w_t(bd) = 1,\\
w_t(au) = w_t(du) = 2,\quad w_t(bu) = w_t(cu) = 1 \quad (u \in \{x,y,z\}),\qquad w_t(xy) = w_t(xz) = w_t(yz) = 2 .
\end{gather*}
The pairs $ad$ and $cd$ are not edges. So $w_0$ arises from $w_1$ by the deletion of the edge~$ab$.

\begin{theorem}\label{thm:main}
We have $\norm{d_{w_t}} = \frac{77}4-\frac t4$ for $0 \le t \le 1$. In particular $\norm{d_{w_1}} = 19$ and $\norm{d_{w_0}} = \frac{77}4$.
\end{theorem}

So the norm strictly decreases while the weight of $ab$ grows from $0$ to~$1$. For $t = 1$ the norm is equal to the maximum of the cut function, which is $19$ and is attained at $\{c,x,y\}$. For all $t \in [0,1]$ this maximum is~$19$, so for $t < 1$ the norm is larger than the maximum. If we add isolated vertices, then the norm does not change, so there are examples on every set with at least seven vertices.

The example was found by a computer search. Since $\norm{d_w}$ is the optimum of a linear program with right-hand side linear in~$w$, it is a convex function of~$w$. So one can try to maximize $\norm{d_{w'}}-\norm{d_w}$ by replacing the first term by a supporting linear function and solving a linear program, and iterating this. With this method we found no example on six vertices.

\section{Proof of the theorem}
A \emph{$w$-polymatroid} is an increasing submodular function $f$ on $2^V$ with $f(\emptyset) = 0$ and
\begin{equation}\label{eq:cut}
f(X)+f(V\sm X)-f(V) = d_w(X) \qquad (X \subseteq V).
\end{equation}

\begin{lemma}\label{lem:sym}
$\norm{d_w} = \min\{f(V) : f \text{ is a $w$-polymatroid}\}$.
\end{lemma}
\begin{proof}
Let $f$ be a $w$-polymatroid. By~\eqref{eq:cut} we have $d_w(X)-f(X) = f(V\sm X)-f(V)$. As a function of $X$ this is decreasing and submodular, and it vanishes for $X = \emptyset$. So $d_w = f+(d_w-f)$ is a monotonic sum-decomposition, and $\norm{d_w} \le f(V)$. Conversely, let $d_w = \varphi_1+\varphi_2$ be a monotonic sum-decomposition, and let
\[
f(X) = \tfrac12\bigl(\varphi_1(X)+\varphi_2(V\sm X)-\varphi_2(V)\bigr).
\]
Then $f$ is increasing and submodular with $f(\emptyset) = 0$. Since $\varphi_1(V)+\varphi_2(V) = d_w(V) = 0$, we get $f(V) = \varphi_1(V)$ and $f(X)+f(V\sm X)-f(V) = \frac12(d_w(X)+d_w(V\sm X)) = d_w(X)$.
\end{proof}

\paragraph{Upper bound.}
Table~\ref{tab:f} defines two functions $f_1$ and $f_0$ on $2^V$. The value at $X$ depends only on $X\cap\{a,b,c,d\}$ and on the number of elements of $X$ in $\{x,y,z\}$. A finite check shows that $f_1$ is a $w_1$-polymatroid and $f_0$ is a $w_0$-polymatroid. Since $d_{w_t}$ is an affine function of~$t$, the function $tf_1+(1-t)f_0$ is a $w_t$-polymatroid for $0 \le t \le 1$, and its value at $V$ is $19t+\frac{77}4(1-t) = \frac{77}4-\frac t4$.

\begin{table}[ht]
\centering\small
\begin{tabular}{l@{\quad}rrrr@{\qquad}c@{\qquad}l@{\quad}rrrr}
\multicolumn{11}{c}{$f_1$}\\
\toprule
& 0 & 1 & 2 & 3 && & 0 & 1 & 2 & 3\\
\midrule
$\emptyset$ & 0 & 10 & 16 & 18 && $bc$ & 11 & 17 & 19 & 19 \\
$a$ & 9 & 15 & 18 & 18 && $bd$ & 12 & 16 & 19 & 19 \\
$b$ & 7 & 15 & 19 & 19 && $cd$ & 14 & 18 & 19 & 19 \\
$c$ & 7 & 15 & 19 & 19 && $abc$ & 14 & 18 & 19 & 19 \\
$d$ & 7 & 13 & 16 & 18 && $abd$ & 19 & 19 & 19 & 19 \\
$ab$ & 14 & 18 & 19 & 19 && $acd$ & 19 & 19 & 19 & 19 \\
$ac$ & 12 & 16 & 19 & 19 && $bcd$ & 16 & 18 & 19 & 19 \\
$ad$ & 16 & 18 & 18 & 18 && $abcd$ & 19 & 19 & 19 & 19 \\
\bottomrule
\multicolumn{11}{c}{}\\
\multicolumn{11}{c}{$4f_0$}\\
\toprule
& 0 & 1 & 2 & 3 && & 0 & 1 & 2 & 3\\
\midrule
$\emptyset$ & 0 & 40 & 64 & 72 && $bc$ & 41 & 67 & 77 & 77 \\
$a$ & 32 & 56 & 69 & 72 && $bd$ & 44 & 61 & 72 & 77 \\
$b$ & 24 & 56 & 72 & 77 && $cd$ & 56 & 72 & 77 & 77 \\
$c$ & 28 & 60 & 76 & 77 && $abc$ & 57 & 72 & 77 & 77 \\
$d$ & 28 & 52 & 65 & 72 && $abd$ & 76 & 77 & 77 & 77 \\
$ab$ & 56 & 72 & 77 & 77 && $acd$ & 72 & 77 & 77 & 77 \\
$ac$ & 44 & 65 & 76 & 77 && $bcd$ & 61 & 72 & 77 & 77 \\
$ad$ & 60 & 68 & 70 & 72 && $abcd$ & 77 & 77 & 77 & 77 \\
\bottomrule
\end{tabular}
\caption{The functions $f_1$ and $4f_0$. The rows are indexed by $X\cap\{a,b,c,d\}$ and the columns by $|X\cap\{x,y,z\}|$.}\label{tab:f}
\end{table}

\paragraph{Lower bound.}
For a function $f$ on $2^V$ and $u,v \notin A$, $u \ne v$, let
\[
I(u;v\,|\,A) = f(A\cup\{u\})+f(A\cup\{v\})-f(A)-f(A\cup\{u,v\}) .
\]
If $f$ is submodular, then this is nonnegative. Below we write sets as words, and $\sum$ without an index is the sum over all \emph{different} terms that we get by permuting the letters $x$, $y$, $z$. The number of terms is given in brackets. Let
\begin{align*}
S(f) ={}& \sum_{v\in V}\bigl(f(V)-f(V\sm\{v\})\bigr)\\
&+\tfrac1{12}\Bigl(\sum I(c;y\,|\,abx)\,[6]+\sum I(b;y\,|\,cdx)\,[6]+\sum I(y;z\,|\,abcd)\,[3]\\
&\qquad\quad+\sum I(y;z\,|\,adx)\,[3]+\sum I(a;d\,|\,bcxy)\,[3]\Bigr)+\tfrac16\sum I(a;d\,|\,xy)\,[3]\\
&+\tfrac14\Bigl(\sum I(d;z\,|\,abcxy)\,[3]+\sum I(a;z\,|\,bcdxy)\,[3]\Bigr)\\
&+\tfrac13\Bigl(\sum I(y;z\,|\,abcdx)\,[3]+\sum I(c;z\,|\,abxy)\,[3]+\sum I(a;b\,|\,cdxy)\,[3]\\
&\qquad\quad+\sum I(b;z\,|\,acdxy)\,[3]\Bigr)\\
&+\tfrac14\bigl(I(a;b\,|\,xyz)+I(b;d\,|\,axyz)+I(a;c\,|\,bxyz)+I(a;d\,|\,bcxyz)\bigr)+\tfrac54\,I(c;d\,|\,abxyz).
\end{align*}
Let $C(X) = f(X)+f(V\sm X)-f(V)$. The coefficients of all values of $f$ agree in the identity
\begin{align*}
f(V) = S(f)&+\tfrac16\sum\bigl(C(abx)-C(abcx)+C(cdx)-C(bcdx)+C(abcdx)\bigr)\,[3]\\
&+\tfrac1{12}\sum C(adx)\,[3]+\tfrac14\,C(abcd).
\end{align*}
Now let $f$ be a $w_t$-polymatroid. Then $S(f) \ge 0$ and $C(X) = d_{w_t}(X)$ by~\eqref{eq:cut}. The values are
\[
\begin{array}{l|ccccccc}
X & abx & abcx & cdx & bcdx & abcdx & adx & abcd\\\hline
d_{w_t}(X) & 18 & 15 & 18 & 16+t & 16 & 17+t & 18
\end{array}
\]
and hence
\[
f(V) \ge \tfrac12\bigl(18-15+18-(16+t)+16\bigr)+\tfrac14(17+t)+\tfrac14\cdot 18 = \tfrac{77}4-\tfrac t4 .
\]
Together with Lemma~\ref{lem:sym} and the upper bound this proves Theorem~\ref{thm:main}.\qed

\begin{remark}
The set functions, the inequalities for $f_1$ and $f_0$, and the identity can be checked by hand in principle, but a computer is more convenient. For $t \in \{0,1\}$ the Lean proof described below contains such a check, with a different linear combination for the lower bound.
\end{remark}

\section{The lower bound from triangle-free subgraphs}
Our example does not decide whether the lower bound that motivated the problem holds.
\begin{question}\label{q}
Let $w$ be a nonnegative weight function on the edges of a graph $G$, and let $H$ be a triangle-free subgraph of~$G$. Is $\norm{d_w} \ge w(E(H))$?
\end{question}
This is true if $H$ is bipartite, since then $w(E(H)) \le \max_X d_w(X)$. If $G$ is a complete graph on $n$ vertices and all weights are equal to~$1$, then $\norm{d_w} = \lfloor n^2/4\rfloor$ by~\cite[Lemma~7.6]{bgils}, and the inequality is Mantel's theorem. In general, $\norm{d_{w'}} = w(E(H))$ holds for the restriction $w'$ of $w$ to $H$, but we cannot use monotonicity to compare $w'$ with~$w$. If $G$ is $K_5$-free, then monotonicity holds by~\cite{wwy}, so the answer is positive. For a fixed graph $H$ the question is a linear program in the pair $(f,w)$. We solved it in floating-point arithmetic for the pentagon and for 22 other non-bipartite maximal triangle-free graphs with six to nine vertices, with arbitrary nonnegative weights on all pairs of vertices, and found no violation. In our example the maximum weight of a triangle-free subgraph is~$19$, both for $w_1$ and for~$w_0$.

\section{Formalization in Lean~4}\label{sec:formal}
{\raggedright The cases $t = 0$ and $t = 1$ of Theorem~\ref{thm:main}, on every finite vertex set with at least seven elements, are formalized in Lean~4 (v4.36.0)~\cite{lean} with Mathlib~\cite{mathlib}. The definitions of the cut function and of the norm come from the formalization of~\cite{bgils} in the repositories \emph{formal-papers} and \emph{formal-papers-2024}~\cite{fp}, where the monotonicity problem is stated as the proposition \texttt{CutSumDecompMonotonicityConjecture}. The code is in the directory \path{cut-norm-monotonicity} of \url{https://github.com/wray-lee/oeis-conjectures-lean} at commit \texttt{8d701cd21bbb171800bb169cb98429bf0a40c68d}. The main theorems are:\par}
{\footnotesize
\begin{verbatim}
theorem CutMono.exists_not_monotone (V : Type*) [Fintype V] [DecidableEq V]
    (hV : 7 <= Fintype.card V) :
    exists w w' : Sym2 V -> R, (forall e, 0 <= w' e /\ w' e <= w e) /\
      sumDecompMin Set.univ (graphCut (T : SimpleGraph V) w) = 19 /\
      sumDecompMin Set.univ (graphCut (T : SimpleGraph V) w') = 77 / 4
theorem CutMono.not_monotonicityConjecture :
    not CutSumDecompMonotonicityConjecture
\end{verbatim}
}
(ASCII notation is used above for readability; the Lean source uses Unicode symbols, and \texttt{T} stands for the complete graph.) The file \path{Proofs/Check/CutCheck.lean} runs \texttt{\#print axioms} on the main theorems and outputs only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, no \texttt{native\_decide}, and no additional axiom. The formula for $0 < t < 1$ and the statements on computer searches are not formalized. A separate Python script in the same directory checks Table~\ref{tab:f}, the identity, and the formula for several values of~$t$ in exact rational arithmetic.

We searched for earlier results on 27 December 2026 on arXiv, Zenodo, OpenAlex, and GitHub, and with a web search. We found no earlier solution of the monotonicity problem for general graphs.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic, and Gemini, Google; Version~1 was reviewed with Gemini) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.


\begin{thebibliography}{9}\raggedright\footnotesize\setlength{\itemsep}{1pt}
\bibitem{bgils} K.~B\'erczi, B.~Geh\'er, A.~Imolay, L.~Lov\'asz, and T.~Schwarcz, Monotonic decompositions of submodular set functions, \emph{SIAM Journal on Discrete Mathematics} \textbf{40} (2026), no.~1, 308--335. \href{https://doi.org/10.1137/24m1675357}{doi:10.1137/24m1675357}, \href{https://arxiv.org/abs/2406.04728}{arXiv:2406.04728}.
\bibitem{fp} Google DeepMind, formal-papers (tag \texttt{v4.36.0}) and formal-papers-2024 (directory \texttt{arxiv/2406.04728}, commit \texttt{386f845d}). \url{https://github.com/google-deepmind/formal-papers}, \url{https://github.com/google-deepmind/formal-papers-2024}.
\bibitem{mathlib} The mathlib Community, The Lean mathematical library, in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, pp.~367--381. \href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.
\bibitem{lean} L.~de~Moura and S.~Ullrich, The Lean~4 theorem prover and programming language, in \emph{Automated Deduction -- CADE 28}, Lecture Notes in Computer Science 12699, Springer, 2021, pp.~625--635. \href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.
\bibitem{wwy} G.~Wang, L.~Wang, and J.~Yue, Submodular decompositions: a bounded-variation counterexample and an exact planar cut formula, \href{https://arxiv.org/abs/2610.40032}{arXiv:2610.40032}, 2026.
\end{thebibliography}
\end{document}